\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbf F}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Ocal}{\mathcal O}

\newcommand{\End}{\operatorname{End}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\ssm}{\mathrm{ss}}

\title[Residual inertia and cyclotomic support]{A cyclotomic support bound for residual inertia of abelian varieties, with a sharp example at 83}
\author{Lin Tao}
\thanks{\raggedright Independent Researcher, Shanghai, China. Correspondence: \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}. ORCID: \href{https://orcid.org/0009-0004-1291-515X}{\mbox{0009-0004-1291-515X}}}
\date{December 19, 2026}
\begin{document}
\begin{abstract}
We give a necessary condition on the simultaneous occurrence of residual inertial characters of an abelian variety over $\Q_p$ that attains semistable reduction over a tamely ramified extension. The condition uses the cyclotomic support of one characteristic polynomial of the finite descent action on the semiabelian special fibre. A finite-flat coefficient extension by direct products preserves its annihilator, even when a scalar action on an individual generic-fibre subquotient need not extend to an integral model. At $p=83$, the condition and a circle spacing argument show that four prescribed level-one characters, up to an arbitrary common inertial twist, cannot occur in dimensions at most five. A six-dimensional example attaining the bound is obtained by deforming a primitive cyclotomic factor of a superspecial Jacobian, using polarized equivariant Serre--Tate theory and an explicit valuation calculation on the descended torsion. We also record the construction for odd $n\geq3$ dividing $p+1$. The statements concern inertial semisimplifications, not specified representations of the full local or global Galois group.
\end{abstract}
\maketitle

\section{The problem and the results}
Let $p$ be an odd prime, $K=\Q_p$, and $I_K\subset G_K$ the inertia subgroup. Denote by $\omega:I_K\to\F_p^\times$ the mod-$p$ cyclotomic character. All characters below are continuous and have values in $\overline{\F}_p^\times$ (with the discrete topology). The wild inertia acts trivially on the simple factors of a finite-dimensional mod-$p$ representation of $I_K$: its finite image is a normal $p$-subgroup, whose fixed vectors in a simple module are nonzero and invariant. Over $\overline{\F}_p$ the remaining tame simple factors are characters.

For a subset $W\subset \Z/(p-1)\Z$, set
\begin{equation}\label{defmin}
 m_p(W)=\min\{\dim A:\ A/\Q_p\text{ abelian},\ \exists\lambda:I_K\to\overline{\F}_p^\times,
 \ \bigoplus_{w\in W}\lambda\omega^w\subset (A[p]|_{I_K})^{\ssm}_{\overline{\F}_p}\}.
\end{equation}
Here $A[p]$ means the geometric $p$-torsion, and the inclusion is an inclusion of semisimple representations. A minimum of an empty set is understood as infinity. There is no polarization restriction in the lower bound. In particular, $\lambda$ is not required to extend to $G_K$ or to be level one. Its coefficient field is arbitrary. The example of interest is
\begin{equation}\label{W}
 p=83,\qquad W=\{3,15,34,46\}\subset \Z/82\Z.
\end{equation}

\begin{theorem}\label{main}
For \eqref{W}, one has $m_{83}(W)=6$. There is an abelian sixfold over $\Q_{83}$ with a polarization of degree prime to $83$, acquiring superspecial good reduction with finite monodromy of order $21$, whose entire residual inertial semisimplification is the sum of the characters $\omega^a$ for
\[
 a\in\{4,8,16,20,32,40,43,51,63,67,75,79\}.
\]
The four characters with exponents $20,32,51,63$ realize \eqref{defmin} with $\lambda=\omega^{17}$.
\end{theorem}

The lower bound combines a simultaneous constraint on residual characters with a circle spacing argument. Its geometric input is the cyclotomic support bound in Theorem~\ref{budget}. The upper bound uses the following family.
\begin{theorem}\label{family}
Suppose that $p$ is odd, $n\geq3$ is odd, and $n\mid p+1$. Put
\[
 J_n^+=\{i\in\Z:1\leq i\leq (n-1)/2,\ (i,n)=1\}.
\]
There is an abelian variety $A/\Q_p$ of dimension $\varphi(n)/2$ with a polarization of degree prime to $p$, potentially superspecial good reduction and finite monodromy of order exactly $n$, such that
\begin{equation}\label{familyformula}
 (A[p]|_{I_K})^{\ssm}_{\overline{\F}_p}
 \simeq\bigoplus_{i\in J_n^+}
 \left(\omega^{(p+1)i/n}\oplus\omega^{1-(p+1)i/n}\right).
\end{equation}
\end{theorem}

The order in these statements is the order of the finite monodromy group, namely the obstruction to semistable reduction over the maximal unramified extension. It is not the order of the image on $A[p]$. The construction will not assert that the wild image on $A[p]$ is trivial, nor that the original representation is a direct sum of its inertial constituents. Superspecial refers to the special fibre of a good model, geometrically. A prime-to-$p$ polarization means an actual polarization whose degree is not divisible by $p$, not necessarily a principal polarization; the associated pairing on the $p$-divisible group is perfect.

\subsection*{Relation to earlier results}
Raynaud's classification of finite flat vector space schemes and its applications to inertia \cite[Prop.~1.2.2, \S1.4, \S3]{raynaud} give the basic valuation bounds. Savitt's coefficient Breuil modules and tame descent computations \cite[\S\S1--3, especially Thm.~3.5 and Ex.~3.7]{savitt} describe characters of individual rank-one vector space schemes with descent. We use these established inputs, not a new classification of finite flat group schemes. Our additional constraint is that the descent weights forced by the chosen integral models must all belong to a \emph{single} cyclotomic support of the original semiabelian variety; it is the annihilator, not the degree or multiplicities of a copied model, that transfers to coefficient subquotients.

The rational finite monodromy bounds of Silverberg and Zarhin \cite{sz} and the recent realizability theorem of Philip \cite[Thm.~4.8 and Cor.~4.9]{philip} concern finite monodromy and its prime-to-$p$ representations. These are essential context, but do not in themselves compute the residual $p$-inertial spectrum over the fixed field $\Q_p$. The use of the cyclic Jacobian $y^2=x^n-1$ and its cyclotomic algebra is also classical; see, in particular, Bisatt \cite[\S4]{bisatt} for this family in characteristic zero and tame torsion. We make no novelty claim for that Jacobian or for lifting or algebraizing an abelian scheme in itself. The construction below uses particular nonzero deformation parameters and computes their effect on residual inertia after descent. Philip's earlier work \cite{philip24} also treats realization by deformation. The added content here is the stated residual character control and its use together with the support obstruction to obtain the sharp minimum for \eqref{W}. This comparison is restricted to the results cited; it is not a priority claim about all related literature.

\section{A common cyclotomic support bound}\label{sec:budget}
Let $K_0=\Q_p^{\mathrm{nr}}$ be the maximal unramified algebraic extension, with residue field $k=\overline{\F}_p$. Suppose $A/K$ of dimension $g$ has semistable reduction over $L=K_0(\pi)$, $\pi^e=p$, with $(e,p)=1$. The extension is cyclic, and let $s(\pi)=\zeta_e\pi$ for a primitive $e$th root of unity $\zeta_e\in K_0$. The N\'eron model over $\Ocal_L$ has identity special fibre $S$, a semiabelian variety with toric rank $t$ and abelian quotient of dimension $g-t$. The action of $s$ induces a $k$-linear group automorphism $s_S$ of $S$, of order dividing $e$. The finite monodromy group acts faithfully on $S$ if $L$ is minimal for semistable reduction over $K_0$ (cf. \cite[Prop.~4.3 and Thm.~5.2]{sz}). In what follows all valuations $v_L$ are normalized by $v_L(\pi)=1$.

Let $\ell\neq p$. We write
\begin{equation}\label{poly}
 P(X)=\det(X-s_S\mid T_\ell S\otimes\Q_\ell)=\prod_{d\mid e}\Phi_d(X)^{m_d},\quad
 \mathcal B=\{d:m_d>0\}.
\end{equation}
The torus has an integral character lattice, and an endomorphism of an abelian variety has an integral, $\ell$-independent characteristic polynomial on the rational Tate module. Hence $P\in\Z[X]$, independent of $\ell$, of degree $2g-t$. All its roots are $e$th roots of unity. If the semistable extension is minimal, the faithfulness implies $\lcm(\mathcal B)=e$. We will use the entire support $\mathcal B$, allowing arbitrary multiplicities, rather than a putative separate budget for each character.

We explain the passage from finite local fields. Choose a finite unramified $K_m/K$ containing $\mu_e$ and large enough that $A$ is semistable over $L_m=K_m(\pi)$. Such a layer exists by finite presentation of the semistable model over the union (equivalently, use the semistable reduction criterion, since $L_m$ and $L$ have the same inertia). The generator $s$ restricts to a generator over $K_m$. Apply the finite-part theorem there and base change along the unramified tower. Indeed the N\'eron mapping property persists under finite unramified extension, and at each torsion level the finite part is selected by the components meeting the special fibre over the henselian base. This selection commutes with unramified extension by uniqueness of the finite and empty-special-fibre decomposition. The inclusions and transition maps thus commute with $s$ and pass to the union. On geometric generic points the action restricts from $G_{K_m}$ to $I_K$, and unramified quotients over $L_m$ become trivial over $L$. No completion of $K_0$ is needed.

We recall another part of semistable reduction. There is a canonical finite part of the $p$-divisible group over $\Ocal_L$, with special fibre $S[p^\infty]$, whose generic fibre embeds in $A[p^\infty]$. Its height is $2g-t$, and the quotient on the generic fibre is unramified of height $t$ over $L$; see Grothendieck's semistable finite-part theorem as used in \cite[\S4.3 and Appendix A.2]{lv}. More explicitly, Grothendieck orthogonality over $\Q_p$ identifies the rational Tate-module quotient with the dual of the Tate module of the toric finite part for the dual abelian variety, with cyclotomic twist. The quotient lattice is free by saturation (the finite part embeds at every torsion level), and is unramified over $L$ because that toric finite part has finite \'etale Cartier dual at every finite level. In particular, reducing the saturated Tate-module sequence modulo $p$, there is a finite flat commutative $p$-killed group scheme $G/\Ocal_L$ with special fibre $S[p]$, an inertia-stable generic representation $V^{\mathrm f}\subset A[p]$, and an exact sequence of $I_K$-modules
\begin{equation}\label{finitepart}
 0\longrightarrow V^{\mathrm f}\longrightarrow A[p]\longrightarrow U\longrightarrow0,
 \qquad\dim_{\F_p} U=t,\qquad I_L|_U=1.
\end{equation}
One uses the finite part of the $p$-divisible group associated with the identity semiabelian special fibre, not arbitrary torsion in components of the N\'eron model. The finite part is natural under base automorphisms, so it carries the semilinear descent isomorphisms relative to $L/K_0$. The generic descent is the one furnished by $A/K$.

Choose compatible tame fundamental characters $\theta_f:I_K\to\F_{p^f}^\times$ by reducing the ratios of conjugates of $p^{1/(p^f-1)}$. In particular $\theta_f^{(p^f-1)/(p-1)}=\omega$. This convention specifies the sign of the residual exponent.

\begin{theorem}[Simultaneous support bound]\label{budget}
In the preceding setting let $\chi=\theta_f^a$ be a constituent of $(V^{\mathrm f}\otimes\overline{\F}_p)^{\ssm}$, where $f$ is its coefficient degree, $N=p^f-1$ and $a_i\in[0,N-1]$ is the representative of $p^ia\bmod N$. There exist integers $j_i,r_i,\delta_i$ with indices read modulo $f$, satisfying
\begin{equation}\label{integerconstraints}
 \begin{split}
 r_i&=ea_i-Nj_i,\qquad 0\leq(p-1)r_i\leq eN,\\
 p r_i-r_{i+1}&=N\delta_i,\qquad 0\leq\delta_i\leq e.
 \end{split}
\end{equation}
For this choice define
\begin{equation}\label{needed}
 D(\chi)=\left\{\frac e{(e,j_i)}:\delta_{i-1}>0\right\}.
\end{equation}
Then $D(\chi)\subseteq\mathcal B$. For any finite collection of constituents of the finite part, the choices can be made so that
\begin{equation}\label{common}
 \bigcup_\chi D(\chi)\subseteq\mathcal B,
 \qquad \sum_{d\in\bigcup_\chi D(\chi)}\varphi(d)\leq2g-t.
\end{equation}
A constituent of $A[p]$ not coming from the finite part must come from $U$, is trivial on $I_L$, and counts against the $t$-dimensional quotient in \eqref{finitepart}. No restriction $e<p-1$ is imposed.
\end{theorem}

\subsection{Coefficient extension without extending scalar endomorphisms}
We first establish the relevant transfer of the annihilator. The map
\[
 \End(S)\longrightarrow\End_{\Q_\ell}(T_\ell S\otimes\Q_\ell)
\]
is injective. Indeed, every endomorphism preserves the torus. If it is zero on the Tate module, it induces the zero maps on the torus and abelian quotient (faithfulness of their Tate modules). It then factors through a homomorphism from the abelian quotient to the torus, necessarily zero. Thus Cayley--Hamilton gives $P(s_S)=0$ as a group endomorphism. In particular the same polynomial annihilates its action on $S[p]$.

Fix $F=\F_{p^f}$ and a basis of $F/\F_p$. Form the group scheme $G_F=G^f$ (a product, not an extension of the base field). Since $G$ is killed by $p$, the ordinary matrix action on $G^f$ defines an action of $M_f(\F_p)$, and the regular multiplication representation of $F$ supplies $F\to\End(G_F)$. On the generic fibre this is $V^{\mathrm f}\otimes_{\F_p}F$. The semilinear descent isomorphisms on $G_F$ act diagonally and commute with this coefficient action.

There is a one-dimensional $F$-subquotient with character $\chi$ in an $I_K$-stable $F$-linear filtration of this generic fibre. To see this, the simple $F$-modules for the tame finite quotient are classified by the irreducible factors of the polynomial of a generator, and the given eigenvalue lies in $F$; restriction to the wild normal $p$-subgroup on a simple module is trivial. Choose a pair $U_1\subset U_2$ of such invariant $F$-subspaces with $U_2/U_1$ affording $\chi$. Over $L$ their scheme-theoretic closures $H_1\subset H_2$ in $G_F$ are finite flat subgroup schemes. Flatness follows from the torsion-free coordinate ring obtained by taking the image in the generic-fibre quotient; this is Raynaud's schematic closure operation \cite[\S2.1]{raynaud}. The subgroup conditions, $F$-linearity and descent stability extend from the schematically dense generic fibre. The finite flat quotient $H=H_2/H_1$ is of rank $p^f$, with an $F$-action and descent data, and its generic fibre has rank one over $F$.

On the special fibre of $G_F$, the diagonal action is annihilated by $P$, since $P$ annihilates the action on $S[p]$. The exact sequence defining $H$ remains exact as finite flat group schemes after base change to $k$. The action preserves both subgroups and their quotient. The same polynomial therefore annihilates the special-fibre descent action on $H_k$:
\begin{equation}\label{ann}
 P(s_H)=0\quad\text{in }\End(H_k).
\end{equation}
This argument does not identify the characteristic polynomial on a product with the original one. A product may increase multiplicities, and \eqref{ann} controls support only. It also does not require the extension of a generic scalar action on any particular original subquotient of $G$. The $F$-action was constructed integrally before taking the subquotient.

\subsection{The valuation and descent weights of a rank-one scheme}
Put $q=p^f$. Choose the place above $p$ in Raynaud's coefficient ring $D$ \cite[\S1.1]{raynaud} using the chosen embedding $F\hookrightarrow k$ and Teichm\"uller lifts. Thus $\Ocal_L$ is a local $D$-algebra containing $\mu_{q-1}$, with $q-1$ invertible. The finite flat $F$-vector scheme $H$ has rank $q$ over a connected base and an \'etale generic fibre. Hence condition $(**)$ of \cite[\S1.2, Prop.~1.2.2]{raynaud} holds. Indeed the integral character projectors split the augmentation ideal, and each summand has rank one by the regular action on the nonzero geometric generic points. These summands are free over the local ring. By \cite[Cor.~1.5.1 and Prop.~1.3.1(2)]{raynaud}, the paired constants have product $w=p$ times a unit. Taking the fundamental characters $c\mapsto[c]^{p^i}$ gives generators $X_i$ with
\begin{equation}\label{raynaudcoordinates}
 X_i^p=\alpha_i X_{i+1},\qquad 0\leq v_L(\alpha_i)\leq e.
\end{equation}
The algebra is generated by the $X_i$ with these relations. In particular the conormal space at the identity of $H_k$ has the classes of $X_i$ as a basis precisely at those positions for which $v_L(\alpha_{i-1})>0$: in the augmentation ideal modulo its square, the only possible nonzero linear terms of the defining equations are $-\bar\alpha_{i-1}X_i$. This is the only information about the special-fibre group needed in the argument.

The generic fibre descends to $K_0$. Take a generator $P_0$ of its one-dimensional $F$-space over an algebraic closure, so that $g(P_0)=\chi(g)P_0$ for $g\in I_K$. On the basic-character line define the generic functions
\[
 Z_i(0)=0,\qquad Z_i(cP_0)=[c]^{p^i}p^{a_i/N}\quad(c\in F^\times),
\]
where $[c]$ is the Teichm\"uller lift and the fractional powers use a compatible choice of tame roots. These functions are defined over $K_0$: applying $g$ to their values gives $[\chi(g)]^{p^i}$ times the original values, precisely the value at $g(cP_0)$. Each is a nonzero vector in the indicated one-dimensional generic character line. Consequently $X_i=c_iZ_i$ with $c_i\in L^\times$. Write $c_i=u_i\pi^{-j_i}$, $u_i\in\Ocal_L^\times$. Then
\[
 v_i:=v_L(X_i(P_0))=\frac{ea_i}N-j_i=\frac{r_i}N,
 \qquad p v_i-v_{i+1}=v_L(\alpha_i)=\delta_i.
\]
At a minimum of the $v_i$, the inequality $p v_i-v_{i+1}\geq0$ gives $v_i\geq0$; at a maximum, $p v_i-v_{i+1}\leq e$ gives $(p-1)v_i\leq e$. This proves all the inequalities and equalities in \eqref{integerconstraints}. The cyclic indexing includes $f=1$ without change. The endpoints are not discarded: if $e\geq p-1$, more than one integral choice of $j_i$ can be allowed.

Since $s$ fixes the Teichm\"uller lifts and the descent is $F$-linear, every character line is stable. A different generator multiplies the descent factor by $s(b)/b$ for a unit $b$, which reduces to one. For the descent pullback on the coordinate ring, $Z_i$ is fixed relative to the semilinear action, so the factor on $X_i$ is $s(c_i)/c_i$. Its reduction is $\zeta_e^{-j_i}$, since $s$ acts trivially on the residue field and $s(\pi)=\zeta_e\pi$. Equivalently, reversing the descent convention inverts every eigenvalue, which does not affect its order. On the conormal space a surviving $X_i$ therefore has eigenvalue of exact order $d_i=e/(e,j_i)$. Differentiating the identity \eqref{ann} gives $\bar P$ annihilating the conormal action (differentiation at the identity is additive on group endomorphisms). Since $p\nmid e$, the reductions of the cyclotomic polynomials $\Phi_d$ for $d\mid e$ are pairwise coprime, and their roots have exact order $d$. It follows that $\Phi_{d_i}$ occurs in $P$. This proves \eqref{needed} and \eqref{common}. The last assertion of Theorem~\ref{budget} follows from \eqref{finitepart}.\qed

\begin{remark}
The obstruction is necessary only. It forgets the multiplicity of descent eigenvalues, the polarizability of a proposed descent representation, and whether distinct candidate finite flat models fit in one abelian variety. The arithmetic application below is an exclusion by these weaker necessary conditions. No sufficiency assertion for support sets is used.
\end{remark}

\section{The exclusion at 83}\label{lower}
We prove that no abelian variety of dimension at most five satisfies \eqref{defmin} for \eqref{W}. A smaller-dimensional example could be multiplied by elliptic curves with good reduction over $\Q_{83}$ to reach dimension five while retaining the four constituents, so it suffices to exclude $g=5$.

\subsection{All finite monodromy orders}
For a fivefold, let $L/K_0$ be the minimal extension for semistable reduction. Its finite monodromy group is faithfully represented on the rational prime-to-$p$ Tate module of the semiabelian special fibre, of dimension $10-t$. The characteristic polynomial of every group element is integral, by the toric and abelian factor descriptions (\cite[Prop.~4.3, Thm.~5.2]{sz}). If its order were divisible by $83$, an element of order $83$ would have a primitive $83$rd root as an eigenvalue by faithfulness and finite order, hence a cyclotomic factor of degree $82$, impossible. The group is therefore a finite tame quotient of inertia, hence cyclic. Thus $L$ has the form used in Section~\ref{sec:budget}. Its generator has a support $\mathcal B$ with
\begin{equation}\label{supportsearch}
 \lcm(\mathcal B)=e,\qquad \sum_{d\in\mathcal B}\varphi(d)\leq 10-t,
 \qquad 0\leq t\leq5.
\end{equation}
\subsection{A circle constraint including the quotient}
Write a tame character $\theta_f^a$ as the point $a/(p^f-1)$ in $\Q/\Z$, using the fixed compatible roots. Products add points, even across different coefficient fields. We claim that every constituent of $A[p]$ has point
\[
 x=y+u\pmod1,\qquad \operatorname{ord}(y)\in\mathcal B,\qquad 0\le u\le 1/(p-1).
\]
For the finite part take $y=j_0/e$ and $u=r_0/(eN)$. Indeed, whenever $\delta_i=0$, substitution in \eqref{integerconstraints} gives $j_{i+1}\equiv p j_i\pmod e$, since $pa_i-a_{i+1}$ is a multiple of $N$. Thus orders propagate unchanged across every zero step. If any step is positive, \eqref{needed} now covers every index. If all vanish, cyclicity forces all $r_i=0$, and \eqref{raynaudcoordinates} gives an \'etale group (the special cotangent space vanishes). Over the strictly henselian base specialization identifies generic and special points equivariantly for descent. Hence \eqref{ann} gives the order assertion directly for the character of the cyclic quotient, with $u=0$.

For $U$ take $u=0$ as well. By the functorial rational orthogonality identification above (\cite[Appendix A.2]{lv}), its characteristic-zero precursor is the Tate representation of the Cartier dual of the lifted toric part of $A^\vee$. This dual is \'etale, so its inertia action is read on the special fibre, on the character lattice of the dual variety's torus tensored with $\Q_p$. A polarization over $K$ induces an equivariant isogeny on the two special tori, since a quasi-inverse up to multiplication extends to the N\'eron models too. Thus the eigenvalue orders are among those in \eqref{poly}, inversion being harmless. The polynomial $P$ therefore kills the action of a lift of $s$ on this rational quotient and hence on its stable quotient lattice and on $U$. Reduction preserves the root orders since $p\nmid e$. This reasoning needs no integral identification of the two toric lattices.

\subsection{Two disjoint pairs}
Scale the circle to circumference $82$. The four points are a translate of $0,12,31,43$. Replace each by its support point $82y$, moving backwards by at most one. The two pairs originally separated by $12$ now have circular distances in $[11,13]$. Every cross distance belongs to
\[
 C=[18,20]\cup[30,32]\cup[38,40],
\]
since the original cross distances were $19,31,39$. Charge each distinct reduced denominator $d$ of the support points its cost $\varphi(d)$ once. The total is at most ten.

We use two elementary spacing observations.
\begin{enumerate}
\item A short pair, with distance in $[11,13]$, has distinct-denominator cost at least six. A cross pair, with distance in $C$, has cost at least five. Indeed the orders of cost at most two are $1,2,3,4,6$, all dividing $12$, and the orders of cost four are $5,8,10,12$. At cost at most five, an order of cost four can occur with no other order except $1$ or $2$. The normalized circular distance is thus a multiple of $1/m$ for some $m\in\{8,10,12\}$. For these three $m$, the intervals $[11m/82,13m/82]$ contain no integer. At cost at most four, an order of cost four must occur alone. Both numerators then are coprime to the common denominator $d$, so the normalized distance has denominator dividing $d$, and dividing $d/2$ when $d$ is even. For $d=5,8,10,12$ this yields divisors of $5,4,5,6$, respectively. Together with the orders of cost at most two, this reduces the cross-distance test to $m\in\{10,12\}$. For each such $m$ and each component $[l,h]$ of $C$, $\lfloor ml/82\rfloor=\lfloor mh/82\rfloor$ and $ml/82$ is nonintegral.
\item If two points of the same denominator $d$ have distance in $[11,13]$, then $d=7$ or $14$. Indeed the reduced denominator $b$ of their normalized difference divides $d$, and even divides $d/2$ for even $d$ since both numerators are odd. With $\varphi(d)\le10$ the odd part of $d$ is among $1,3,5,7,9,11,15$ (primes at most eleven, with only $3$ admitting a square). Multiplying by powers of two under the same cost bound gives $b\le 15$, with $13$ impossible. For $11/82\le k/b\le13/82$ in lowest terms, $k=1$ or $2$. The first forces $b=7$, the second allows only $13$ or $14$, both excluded. Thus $7\mid d$, giving the claim by cost. Differences at this same denominator are multiples of $82/7$, none in $C$.
\end{enumerate}
The two short pairs must share a denominator $d$, since each costs at least six and the total is at most ten. The two occurrences of $d$ across the pairs have distance in $C$, so $\varphi(d)\geq5$. Euler's totient is even for $d>2$, hence $\varphi(d)\geq6$. If one short pair used $d$ twice, the second observation would give $d=7$ or $14$, and the distance from either of those endpoints to the occurrence of $d$ in the other pair could not lie in $C$. Thus each short pair uses $d$ exactly once. The two remaining endpoints have combined distinct-denominator cost at most four and are across the pairs, contradicting the cross-distance bound. This proves $m_{83}(W)\geq6$ for arbitrary common twists.

\section{A superspecial cyclotomic factor}\label{special}
We now prove Theorem~\ref{family}. Fix $p,n$ as in that theorem. Write $k_1=\F_p$ and $k_2=\F_{p^2}$, and choose a primitive $n$th root $\zeta$ in $k_2$, also denoting its Teichm\"uller lift by $\zeta$. Thus $\zeta^p=\zeta^{-1}$. The curve
\[
 C/k_1:\quad y^2=x^n-1
\]
has a smooth projective model, of genus $(n-1)/2$, since $p\nmid 2n$. Its Jacobian is denoted $J$. The automorphism $(x,y)\mapsto(\zeta x,y)$ induces an automorphism $\alpha$ of $J_{k_2}$ by Albanese functoriality; it preserves the canonical principal polarization. The nontrivial element $\tau$ of $\operatorname{Gal}(k_2/k_1)$ sends $\alpha$ to $\alpha^{-1}$. The basis $x^{i-1}dx/y$ of regular differentials has eigenvalues $\zeta^i$, for $1\leq i\leq(n-1)/2$, under pullback. With this covariant choice of $\alpha$ the action on the Lie algebra has the same eigenvalues, by the duality of a linear map with its pullback on linear forms.

Let $E$ be the central idempotent in $\Q[C_n]$ projecting onto the primitive $n$th-root characters. In terms of $\alpha$ its expression is
\begin{equation}\label{idem}
 E=\frac1n\sum_{j=0}^{n-1}c_n(j)\alpha^j,\qquad
 c_n(j)=\sum_{d\mid(n,j)} d\,\mu(n/d),
\end{equation}
where $\mu$ is the M\"obius function. The identity follows by finite Fourier orthogonality (the Ramanujan sum is the sum over primitive roots). In particular $E^2=E$, $nE$ is an integral endomorphism, and $c_n(j)=c_n(-j)$. Thus $nE$ is defined over $k_1$ and $E$ is self-adjoint for the Rosati involution. Put $B_0=\operatorname{im}(nE:J\to J)$, an abelian subvariety over $k_1$. Since $p\nmid n$, $E$ acts integrally on $J[p^\infty]$ and
\begin{equation}\label{pdivproj}
 B_0[p^\infty]=E J[p^\infty].
\end{equation}
Indeed $nE$ factors through $B_0$ and restricts there to multiplication by $n$, which is invertible on its $p$-divisible group. The image of $E$ on the Lie algebra has precisely the weights indexed by $J_n^+$, and hence $\dim B_0=\varphi(n)/2$. The restriction $\mu_0$ of the canonical principal polarization of $J$ to $B_0$ is a polarization. Its induced pairing on $B_0[p^\infty]$ is perfect: the idempotent and its complement give an integral orthogonal splitting of the original perfect pairing, so the restricted pairing on each summand is perfect. Equivalently $p\nmid\deg\mu_0$. No assertion that $\mu_0$ is principal is needed.

The Hasse--Witt matrix of $C$ has entries given, up to transposition of the indexing convention, by the coefficients of $x^{pi-j}$ in $(x^n-1)^{(p-1)/2}$ for $1\leq i,j\leq(n-1)/2$. This follows from the Cartier operator on the displayed differential basis. Every occurring exponent is a multiple of $n$, whereas $pi-j\equiv-i-j\pmod n$ is nonzero since $2\leq i+j\leq n-1$. The Hasse--Witt matrix vanishes; equivalently the Cartier operator on differentials vanishes. Thus the $a$-number of $J$ equals its dimension, and by the standard superspecial criterion it is superspecial over $\bar k_1$ (see, e.g., the Dieudonn\'e description in \cite{chaiort}). Because \eqref{pdivproj} is an actual integral direct factor, the $a$-number and dimension add over the splitting, so $a(B_0)=\dim B_0$. In particular its $p$-divisible group is connected and $B_0$ is superspecial. This supplies an actual polarized geometric special fibre, not just a rational isocrystal.

\subsection{Height-two summands over the prime field}
The endomorphism $\beta=\alpha+\alpha^{-1}$ of $B_0$ is defined over $k_1$ and self-adjoint. It satisfies the polynomial relation
\[
 \prod_{i\in J_n^+}(\beta-r_i)=0\quad\text{on }B_0[p^\infty],\qquad
 r_i=\zeta^i+\zeta^{-i}\in\Z_p.
\]
Here the relation follows in the cyclotomic algebra from $\Phi_n(\alpha)=0$ on the primitive factor. The $r_i$ are distinct modulo $p$: if nonzero elements $x,y$ of $k_2$ satisfy $x+x^{-1}=y+y^{-1}$, then $x=y$ or $x=y^{-1}$. The chosen $i$'s represent distinct inverse pairs. The interpolation idempotents in $\Z_p[\beta]$ (denominators $r_i-r_j$ are units) therefore give a direct sum of $p$-divisible groups over $k_1$,
\begin{equation}\label{blocks}
 B_0[p^\infty]=\bigoplus_{i\in J_n^+} G_{i,0}.
\end{equation}
The Lie algebra of each summand is a line with $\alpha$ acting by $\zeta^i$ over $k_2$. Because the idempotents are self-adjoint and $\mu_0$ is prime to $p$, each summand is self-dual with a perfect alternating pairing into the multiplicative $p$-divisible group. The height of a self-dual $p$-divisible group is twice its dimension, so each summand has height two and dimension one. It is connected. The summands are orthogonal, and their inherited principal quasi-polarizations are preserved by $\alpha$ over $k_2$. The adjective principal here applies to a quasi-polarization of a $p$-divisible group, not to a claimed principal polarization of $B_0$.

\section{An equivariant lift and effective descent}\label{lift}
The point of the next step is to construct a good model over a specified ramified field, together with a descent datum on its generic fibre to $\Q_p$. Lifting $B_0$ without the datum would not prove the assertion over $K$.

\subsection{The deformation action on a single height-two block}
Fix $i\in J_n^+$, and abbreviate $G_{i,0}$ to $G_0$. Its connected one-dimensional formal group has height two. By Lubin--Tate theory \cite[Thm.~3.1 and Prop.~3.3]{lt}, its marked deformation functor is represented by $\Z_p[[t]]$, with base change to $W(k_2)[[t]]$. Markings are isomorphisms $\iota:G_0\to G\bmod\mathfrak m$; an isomorphism of marked deformations is required to intertwine the markings. With this convention the action of $\alpha_i=\alpha|_{G_0}$ is re-marking by $\iota\circ\alpha_i$.

We describe a suitable eigenparameter. For a formal coordinate $x$ compatible with a fixed special-fibre coordinate through the marking, the coefficient $H$ of $x^p$ in the $p$-series, modulo $p$, is a parameter for height two, up to multiplication by a unit. This is the usual first height parameter in the Lubin--Tate normal form. To compute its transformation on the relative cotangent line, recall that in characteristic $p$ the $p$-series has no nonzero terms of degree less than $p$. Changing the marking by $\alpha_i$ changes the linear part of the compatible coordinate to $\zeta^{-i}x$ modulo the maximal ideal. For a coordinate change $x'=cx+O(x^2)$, the coefficient of the first possible term $x^p$ modulo $p$ changes by $c^{1-p}$; higher coordinate terms cannot contribute to this coefficient. It follows on $(p,t)/(p,t^2)$ that the re-marking pullback $\alpha_i^*$ has eigenvalue
\[
 q_i=\zeta^{(p-1)i}.
\]
Take $t$ from the ring over $\Z_p$ and define in the base-changed ring
\begin{equation}\label{linearize}
 u_i=\frac1n\sum_{j=0}^{n-1}q_i^{-j}(\alpha_i^*)^j(t).
\end{equation}
The finite-order action is over $W(k_2)$, so $\alpha_i^*u_i=q_i u_i$ exactly. Moreover $u_i\equiv t\pmod{(p,t^2)}$ and lies in the maximal ideal; hence it is a formal parameter, even if it has a constant term divisible by $p$. The formal inverse function theorem gives $W(k_2)[[t]]=W(k_2)[[u_i]]$. Since $\tau$ conjugates $\alpha_i$ to its inverse and sends $q_i$ to $q_i^{-1}$, it fixes the sum \eqref{linearize} by reindexing. Thus $u_i$ is already defined over $\Z_p$. We have only linearized the action of this finite cyclic group of order prime to $p$, not the action of the full stabilizer of the formal group. The underlying marked lift is supplied by Lubin--Tate theory before it is equipped with descent. No ordinarity assumption is used; the special fibre is superspecial, not ordinary.

\subsection{Specifying the lift over a dihedral extension}
Let $K_2/\Q_p$ be the unramified quadratic extension and let $L'=K_2(\varpi)$ with $\varpi^n=p$. It is Galois over $\Q_p$, with generators
\[
 s(\varpi)=\zeta\varpi,\ s|_{K_2}=1,\qquad
 \tau(\varpi)=\varpi,\ \tau|_{K_2}=\operatorname{Frob},\qquad
 \tau s\tau^{-1}=s^{-1}.
\]
The ring of integers is complete and has residue field $k_2$. For each $i$ let $G_i$ be the marked deformation over $\Ocal_{L'}$ defined by
\begin{equation}\label{parameters}
 u_i\longmapsto\varpi^{h_i},\qquad h_i=n-2i.
\end{equation}
In particular $1\leq h_i\leq n-2$. Since $p\equiv-1\pmod n$, $h_i\equiv(p-1)i\pmod n$; thus the parameter values are taken by $s$ to $q_i$ times themselves, and fixed by $\tau$. The equalities of maps from the deformation ring are equalities of marked deformation classes. With the convention above, $s^*G_i$ with its natural marking is isomorphic to $G_i$ with the re-marking by $\alpha_i$. Hence there is an isomorphism
\[
 d_s:s^*G_i\longrightarrow G_i
\]
whose special-fibre reduction (via the markings) is $\alpha_i$. The invariance under $\tau$ similarly gives $d_\tau:\tau^*G_i\to G_i$ with the canonical prime-field identification on the special fibre. In this convention the action on a point is obtained by applying the base-field automorphism to its coordinates, then applying $d_s$ or $d_\tau$.

Explicitly, if $\iota$ is the original marking, the comparison satisfies $\bar d_s\circ s^*\iota=\iota\circ\alpha_i$. In particular the reduction of $d_s\circ s^*d_s\circ\cdots\circ(s^{n-1})^*d_s$ is the identity, and conjugation by the Frobenius identification replaces $\alpha_i$ by $\alpha_i^{-1}$.

The isomorphisms are unique with their prescribed reductions, by rigidity of marked deformations (or the uniqueness statement of \cite[Prop.~3.3]{lt}). Each of the relations $s^n=1$, $\tau^2=1$ and $\tau s\tau^{-1}=s^{-1}$ holds on the special fibre of the corresponding composite; uniqueness therefore gives the relations for the lifted isomorphisms. This is a genuine semilinear descent datum. In particular it does not assert that $\alpha_i$ itself lifts to a linear endomorphism of $G_i$ over $\Ocal_{L'}$. That stronger statement would generally be incompatible with \eqref{parameters}.

\subsection{Polarization, Serre--Tate equivalence, and algebraization}
We verify that these blockwise lifts are lifts of an abelian variety. The height-two, dimension-one $G_{i,0}$ has its inherited perfect alternating quasi-polarization. It lifts uniquely to the deformation $G_i$. Indeed the Grothendieck--Messing criterion for lifting a homomorphism is compatibility with the lifted Hodge filtration; for a self-dual group, lifting an alternating quasi-polarization means that this filtration is its own annihilator in the paired crystal. In height two and dimension one, the Hodge filtration is a rank-one direct summand of a rank-two module with a perfect alternating pairing. Every such line is its own orthogonal complement (choose a generator and a complementary basis vector). The criterion is therefore automatically satisfied for each small divided-power thickening. The uniqueness of the lift of a homomorphism is the rigidity in this theory. The lifted map is again an isomorphism and alternating by rigidity and reduction. One may apply the criterion successively on $\Ocal_{L'}/(\varpi^m)$: the successive square-zero kernels are killed by $p$ and admit square-zero divided powers. To check compatibility with those on $p$, if $p$ is nonzero on the larger quotient then $m\geq n$. For $z$ in the kernel and in $p\Ocal_{L'}/(\varpi^{m+1})$, a representative divisible by $p$ has valuation at least $m$; for $r\geq2$, the canonical divided power $z^r/r!$ has valuation at least $rm-nv_p(r!)\geq m+1$ since $p$ is odd. If $p$ is zero on that quotient the compatibility is automatic. Passing to the compatible system gives the quasi-polarization of $G_i$. See \cite[\S2, Thms.~2.4, 2.7, 2.11]{chaiort} for the crystalline and Serre--Tate deformation statements. This explains why lifting the polarization adds no equation on the one-dimensional deformation ring in this particular rank-two situation. It is not a claim that all higher-dimensional unpolarized deformations are algebraizable.

The isomorphisms $d_s,d_\tau$ preserve these quasi-polarizations: the base-changed and transported pairings have the same reduction, and uniqueness of the lift forces equality. The sum of the $G_i$ with its orthogonal direct sum pairing is a marked, polarized $p$-divisible deformation of $(B_0,\mu_0)[p^\infty]$ over $\Ocal_{L'}$, with a semilinear descent datum. For every $m$ the Serre--Tate equivalence over $\Ocal_{L'}/(\varpi^m)$ yields a marked abelian scheme deforming $B_0$ with lifted polarization. Its full faithfulness for homomorphisms realizes the $d_s,d_\tau$ on the abelian schemes: their reductions are the actual morphisms $\alpha$ and the prime-field identification on $B_0$, not arbitrary automorphisms of its $p$-divisible group. These deformations and isomorphisms are compatible under reduction, and satisfy the cocycle by full faithfulness. The lifted polarization is an actual polarization on each Artinian base, since its reduction is one and it is a symmetric homomorphism lifting it.

For clarity, algebraization can be ensured by a relatively ample formal line bundle. The Poincar\'e bundle on each abelian scheme times its dual, pulled back by the graph of the lifted symmetric polarization homomorphism, yields a compatible system of line bundles inducing twice the polarization; on the special fibre this is ample. The existence theorem for projective formal schemes with an ample line bundle \cite[Tag 089A]{stacks} gives an algebraization $B$ over $\Ocal_{L'}$. Formal GAGA algebraizes the group law, the identity, inverse, polarization and the semilinear isomorphisms. The algebraization is an abelian scheme: its formal reductions are smooth proper group schemes with connected fibres, and smoothness and connectedness extend over the local base. The identities and cocycle hold by faithfulness of formal completion on proper schemes. The polarization is prime to $p$, either by constancy of degree or by the perfect lifted pairing on the $p$-divisible group. This argument does not require a chosen polarization line bundle itself to descend; the polarization morphism does.

Finally the generic fibre $B_{L'}$ has a finite Galois descent datum relative to $L'/K$. Effective descent for projective varieties applies (an ample line bundle may be made invariant with compatible descent by tensoring all conjugate translates). It gives an abelian variety $A/K$ with $A_{L'}\simeq B_{L'}$ and its descended polarization. The dimension is $\varphi(n)/2$. The prime-to-$p$ Tate module over $L'$ is unramified and identifies with the special-fibre Tate module by good reduction; under inertia of $K$ the finite descent action is that of $\alpha$ or its inverse according to the pullback convention. On the primitive factor this action has order exactly $n$ (already on a Lie weight prime to $n$). It acts faithfully on the Tate module, so the finite monodromy group has exactly order $n$, by the semistable reduction criterion. The special fibre is $B_0$ geometrically. This establishes the geometric part of the construction over the original field, rather than merely a lift over an unspecified extension.

\section{Computing the descended residual characters}\label{characters}
We use normalized valuation $v_{L'}(\varpi)=1$. On the lifted one-dimensional height-two formal group $G_i$ choose an integral coordinate $x$. Its $p$-series has linear term $px$. The coefficient of $x^p$ has valuation exactly $h_i$: modulo $p$ it is a unit times the relative parameter $u_i$, and $0<h_i<n=v_{L'}(p)$. The coefficients of $x^j$ for $1<j<p$ are divisible by $p$, since multiplication by $p$ factors through relative Frobenius modulo $p$. For $p<j<p^2$ their valuations are at least $h_i$, since they vanish on the height-two special fibre and the universal maximal ideal is $(p,u_i)$. The coefficient of $x^{p^2}$ is a unit, and all later coefficients are integral. Consequently the part of the Newton polygon with strictly negative slopes has vertices exactly
\begin{equation}\label{np}
 (1,n),\quad(p,h_i),\quad(p^2,0).
\end{equation}
The middle vertex lies strictly below the chord joining the endpoints because $h_i(p+1)<np$; this follows from $h_i=n-2i$ and $n\leq p+1$, with $i\geq1$. The nonzero formal $p$-torsion points therefore have the two valuations
\begin{equation}\label{valuations}
 \begin{array}{c|c}
 \text{multiplicity}&v_{L'}(x(P))\\\hline
 p-1&(n-h_i)/(p-1)\\
 p^2-p&h_i/(p(p-1))
 \end{array}
\end{equation}
by the Newton polygon theorem applied to the distinguished $p$-series, or to its Weierstrass polynomial. The roots are simple in characteristic zero. All points of $G_i[p]$ are in the formal neighborhood, since the special fibre is connected. The larger valuation is the first one in \eqref{valuations}. Together with zero, the $p-1$ closest nonzero points form a subgroup $C_i$ of order $p$: integral formal addition and inversion preserve a positive valuation lower bound. All Galois and descent isomorphisms preserve this subgroup, since the isomorphisms in integral coordinates have unit linear coefficient. Thus we have a genuine invariant line of the descended $\F_p$-representation, not just a set of points of a given valuation over $L'$.

Let $\eta:I_K\to\mu_{n(p-1)}(\overline{\F}_p)$ be the character obtained by reducing the ratio of conjugates of $p^{1/[n(p-1)]}$. Then $\eta^n=\omega$ and the ratio for $\varpi$ is $\eta^{p-1}$. Set $\delta_i=n-h_i=2i$. For a nonzero point $P\in C_i$, its $K$-normalized coordinate valuation is $\delta_i/[n(p-1)]$. The ratio $x(P)/p^{\delta_i/[n(p-1)]}$ is a unit in the valuation ring of the algebraic closure. Since inertia acts trivially on its residue, for $g\in I_K$,
\begin{equation}\label{ratiobase}
 \overline{\frac{g(x(P))}{x(P)}}=\eta(g)^{\delta_i}.
\end{equation}
The descent map associated to the image of $g$ in $\operatorname{Gal}(L'/K_2)$ has special-fibre differential $\alpha_i^j$ when $\eta(g)^{p-1}=\zeta^j$. Its linear factor on points is therefore $\eta(g)^{(p-1)i}$. All nonlinear terms have higher valuation. The actual Galois action on $C_i$ is the base action in \eqref{ratiobase} followed by this descent map. For an $\F_p$-scalar $c\in\F_p^\times$, the coordinate of $[c]P$ divided by $x(P)$ reduces to $c$, since multiplication by an integer representing $c$ has that linear coefficient. Hence the character of $C_i$ is
\begin{equation}\label{actualcharacter}
 \eta^{\delta_i+(p-1)i}=\eta^{(p+1)i}
 =\omega^{(p+1)i/n}.
\end{equation}
This derivation fixes the sign of the exponent on the original inertia group, rather than determining it only after restriction to $I_{L'}$.

Each height-two block of the generic $p$-divisible group descends, with its perfect alternating pairing, by the blockwise compatible data. At level $p$ its determinant character is therefore $\omega$ (the multiplier of the Weil pairing). The quotient line of $G_i[p]$ has character $\omega^{1-(p+1)i/n}$. Taking the direct sum proves the full spectrum \eqref{familyformula}, completing Theorem~\ref{family}. No claim about integral idempotents in $\End(A)$ is required for this splitting of the $p$-divisible representation.

\section{The six-dimensional realization and scope}\label{conclusion}
For $p=83$, take $n=21$. Then $J_n^+=\{1,2,4,5,8,10\}$, $\dim B_0=6$, and $(p+1)/n=4$. The parameters, first Newton slopes and resulting exponents are as follows, with all exponents in $\Z/82\Z$.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$i$&$h_i$&$\delta_i$&Line exponent&Quotient exponent\\
\midrule
1&19&2&4&79\\
2&17&4&8&75\\
4&13&8&16&67\\
5&11&10&20&63\\
8&5&16&32&51\\
10&1&20&40&43\\
\bottomrule
\end{tabular}
\end{center}
The two blocks $i=5,8$ supply precisely the four desired exponents $17+W$, with distinct entries. In fact these two height-two summands give a four-dimensional orthogonal direct summand of the residual representation with perfect pairing and multiplier $\omega$. This stronger realization is not assumed in the lower bound. We obtain $m_{83}(W)\leq6$, which, together with Section~\ref{lower}, proves Theorem~\ref{main}.

Theorems~\ref{budget} and \ref{main} address a local geometric constraint and a sharp local example. The support bound applies to semistable reduction reached through a tame extension; wild finite monodromy outside the dimension argument of Section~\ref{lower} is not treated. The general family in Theorem~\ref{family} has exactly the stated odd $n\mid p+1$ domain. It yields particular spectra, not a characterization of possible spectra, and no general minimality beyond Theorem~\ref{main} is asserted. The argument neither classifies all six-dimensional realizations of \eqref{W} nor decides the existence of models with other common twists. It fixes neither Frobenius eigenvalues nor extension classes of a specified full $G_{\Q_{83}}$-representation. It establishes no global realization or global minimum. The numerical profile is taken as the input \eqref{W}; no external provenance for that profile is needed for the theorem.

\subsection*{Reproducibility}
As an optional independent arithmetic cross-check, the supplement contains \texttt{verify.py}, a small deterministic integer calculation of the exclusion and of the exponents in the construction. For this test each target generates the same coefficient field as the twist, of degree $f\le10$ since its entire Frobenius orbit occurs. Two orbits cannot intersect: multiplying a relation $\lambda^{p^j-1}=\omega^{w-w'}$ by its next $f-1$ successive $p^j$-conjugates would imply $82\mid f(w-w')$, impossible since every nonzero difference has order at least $41$. Hence $4f\le10$. The program tests $f=1,2$ using \eqref{integerconstraints} and charges an orbit outside the finite part $f$ quotient dimensions with $I_L$ acting trivially. It checks all support sets and coefficient twists directly, including large ramification and the toric escape capacity; it does not call a database or an external model. It also checks the cyclotomic projector identity, Hasse--Witt vanishing, parameter inequalities, descent congruences and level-one exponents for the $p=83,n=21$ example. The analytic and algebraic-geometric arguments are in the text, and are not claimed to be mechanically verified by this script. The supplement provides checksum and replay instructions.

\section*{Data Availability}
This study uses no empirical dataset. The supplement provides optional arithmetic checks.

\section*{AI Assistance}
AI tools assisted with drafting, organizing the argument, and preparing verification material. OpenAI Codex assisted with checking derivations, editing the manuscript, and revising the verification code and submission files. The author is responsible for the final content.

\section*{Acknowledgments}
The author thanks Yin Hai Ning for identifying the error in the spacing bound and for comments on the descent argument.

\section*{Funding}
This research received no external funding.

\section*{Conflicts of Interest}
The author declares no conflicts of interest.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}